\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Boolean auxiliary variables in polynomial calculus}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Size Lower Bounds for Polynomial Calculus with Boolean Auxiliary Variables},
  pdfkeywords={proof complexity, polynomial calculus, extension variables, group programs, proof size}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\PCR}{\mathsf{PCR}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\PC}{\mathsf{PC}}
\newcommand{\C}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\operatorname{wt}}
\begin{document}
\title{Size Lower Bounds for Polynomial Calculus\\[2pt] with Boolean Auxiliary Variables}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
We study expanded polynomial calculus proofs with arbitrarily
many Boolean auxiliary variables. Their interpretations may use
all $N$ input bits and may overlap without restriction.
Suppose the original equations have no refutation of degree
at most $D$ over $\F_p$. Assign each symbol a positive weight
bounding the degree of its Boolean interpretation on the full
cube, and let $a$ be the largest weight. Assume each premise
has weight at most $D/4$ and its image is derivable within
degree $D$ after scalar extension. If $64pa\le D\le N$, every
refutation over a finite extension of $\F_p$ uses at least
$\exp\big((D/(32pa))(D/(16N))^a\big)$ distinct monomial
supports, including in polynomial calculus with resolution.
We apply Pang's common multiplier to supports and prove a
compatibility identity for multiplication.
For abelian flow contradictions on doubled expanders we characterize
which field characteristics suffice for polynomial size when
private weights are bounded and fields exchange input clauses.
On the same modulo-seven instances in characteristic two,
nonnested programs over any fixed finite $2$-group require
exponential proof size, while $A_5$ admits polynomial size and
constant formal degree.
\end{abstract}

\section{What does a name cost?}\label{sec:intro}

An auxiliary bit can stand for a function of many inputs. In
characteristic two, every parity of the input bits has a linear
representation. One can introduce a bit for each parity used in
a proof, reuse these bits, and form long products of them. A
degree--size estimate that counts all these new
variables may give little information. Substituting the linear forms into a long
product may itself cause exponential expansion.

We ask for a lower bound in terms of the original variable count
and the degrees of the individual functions. Two distinctions
matter. First, an auxiliary bit must take values in $\{0,1\}$ on
the entire original cube. Even linear functions with other values
can defeat the bound (Example~\ref{ex:sign}). Second, we bound the
weighted degrees of the \emph{premises}. The proof may use
products of arbitrary degree.

\subsection{Main theorem}

Throughout, $p$ is a prime, $X=(x_1,\ldots,x_N)$ and $K$ is a
finite extension of $\F_p$. A polynomial calculus ($\PC$) line
is a polynomial equated to zero. The rules are linear combination
of two earlier lines over the coefficient field and multiplication
of an earlier line by a single formal variable. A refutation
ends in $1$. Boolean variables have axioms $x^2-x$. Polynomial
calculus with resolution ($\PCR$) also uses formal twins
$\bar x$ with Boolean axioms and $x+\bar x-1$.
We collect like terms, with no free multilinearization.
Thus $x^2$ and $x$ are different formal monomials. Any reduction
of a power must be justified by the proof rules.

Let $\mathcal Q$ be a system over $\F_p$ on $X$ containing the
Boolean axioms. For a positive integer $D$, write $\C_D$ for the space of polynomials having
a $\PC$ derivation from $\mathcal Q$ in which every line,
including each premise used, has total degree at most $D$.
Put
$\C_D^K=K\otimes_{\F_p}\C_D$, the $K$-linear span of these
consequences. All logarithms are natural.

A \emph{Boolean interpretation} assigns to every formal symbol
$z$ a multilinear polynomial $h_z\in\F_p[X]$ taking values in
$\{0,1\}$ on $\{0,1\}^N$. Original bits read themselves and
twins read complementary functions. The map $\sigma(z)=h_z$
extends to a polynomial homomorphism over $K$. Give $z$ an
integer weight $a_z\ge\max\{1,\deg h_z\}$, with original bits
and their twins of weight one. Define
\[
    a=\max_z a_z,\qquad
    \wt\Big(\prod_z z^{e_z}\Big)=\sum_z a_z e_z .
\]
The weighted degree of a polynomial is the maximum weight of
a monomial with nonzero coefficient, and zero for the zero
polynomial. Our size $s$ is the number of lines plus the total
number of monomial occurrences in their expanded forms, counting
all used premises. The same lower bounds hold if one also
charges for indices, exponents and definitions.

\begin{theorem}[Size bound independent of the auxiliary variable count]
\label{thm:main}
Suppose $64pa\le D\le N$ and $1\notin\C_D$. Consider any expanded
$\PC$ or $\PCR$ refutation over $K$ with a Boolean interpretation.
Suppose that for each initial line $A$ used in it,
\[
        \wt(A)\le D/4 \qquad\text{and}\qquad
        \sigma(A)\in\C_D^K .
\]
If $J$ is the number of distinct supports of its formal monomials,
then
\begin{equation}\label{eq:main}
      \log s\ \ge\ \log J\ \ge\
          \frac{D}{32pa}\left(\frac{D}{16N}\right)^a .
\end{equation}
The support of a monomial is the set of symbols occurring
with positive exponent. There is no bound on the
number of auxiliary variables, their overlap, or the maximum
degree of a derived line.
\end{theorem}

Thus $u^2v$ and $uv$ contribute one support between them,
whereas $uv$ and $\bar u v$ contribute two. We count a support
only once across the entire refutation. For $D=\Omega(N)$ and
fixed $p,a$, even this count is exponential in $N$.

\hl{Checking the premises}
The hypotheses hold for original axioms
within the weight bound and for auxiliary equations of permitted
weight whose images are identities on the cube. A nonidentity
supplied as a premise must separately satisfy the derivability
condition. On an inconsistent system, checking only its values on
solutions would impose no condition at all.

For example, if $\ell$ is affine over a fixed finite field
$K$ of order $Q$, a bit testing $\ell(X)=c$ is represented by
$1-(\ell(X)-c)^{Q-1}$. Multilinearization does not increase
its degree. Its coefficients after multilinearization lie in
$\F_p$ by Boolean interpolation, since its values are zero and
one. Thus one can simultaneously use an arbitrary number of such
tests on overlapping sets of input bits. Writing $z_c$ for the
test of value $c$, the equations
\[
  \sum_{c\in K}z_c=1,\qquad z_c z_{c'}=0\quad(c\ne c'),\qquad
  \sum_{c\in K} c z_c=\ell(X)
\]
become identities on the cube. Their weighted degrees are at
most $2(Q-1)$ with weight $Q-1$ per test. No sparsity condition
on $\ell$ is required.

\Needspace{10\baselineskip}
\subsection{Approach and applications}

For every support $M$ actually used, we approximate the event that
all its symbols equal one. Pang's common-multiplier theorem supplies
a single polynomial $f$ that annihilates the relevant errors modulo
$\C_D$ while $f\notin\C_D$. We assign the same approximator to
every occurrence of a given support. A single identity for
adjoining a monomial to a support handles both the initial lines
and multiplication in $\PC$. An exact linear map handles
cancellation. The proof never expands the interpretation of a
long derived monomial.

Section~\ref{sec:exchange} allows several fields to use their
own auxiliary languages. A private clause can be reused within
one field. An ordinary clause on the input bits can be sent to
all fields. For finite abelian flow equations on doubled expanders
we prove an exponential lower bound with unrestricted sharing
when symbol weights and private premise weights are bounded by
constants and all verifying characteristics are coprime to the
group orders. Section~\ref{sec:primary} gives the exact criterion for
general charges. Section~\ref{sec:programs} compares two choices
of group programs on the same input. The positive construction
uses only nonnested programs and pays for every state variable.

\subsection{Prior work and scope}

The classical degree--size relation for $\PC$ and its twin-variable
version concern proofs over a specified set of variables
\cite{IPS,ABRW}. Galesi and Lauria~\cite[Lemma~9]{GL} use a
semantic degree of whole lines in $\PCR_k$. Here the degree
of a product after substitution may grow with $N$ even when
each factor is linear.

Impagliazzo, Mouli and Pitassi~\cite{IMP} and Dahiya, Mahajan
and Mouli~\cite{DMM} study extensions over finite fields.
Their parameters include the number of extensions and the
number of inputs per extension. See also the comments on the
ECCC reports cited there. In particular, Mouli's correction to
the extension-variable result in~\cite{DMM} specifies disjoint
input sets. Here a single bit can depend on all inputs, and
any number of bits may share those inputs. We require Boolean
values on the full cube and control of the premises. No such
conclusion for arbitrary field-valued extensions follows. The sign encoding discussed in~\cite{DMM,Mouli}
illustrates the distinction.

We use the rank method and simultaneous multiplier of
Pang~\cite[Theorem~4.3]{Pang}, building on Braun~\cite{Braun}.
Pang approximates disjunctions of polynomial equations for
resolution over polynomials. A single product vanishes when some
factor vanishes. A linear combination of such products may also
vanish by cancellation between nonzero terms.
Section~\ref{sec:mult} gives the needed rank argument explicitly.
Section~\ref{sec:transport} adapts the approximation to arbitrary
linear combinations and variable multiplications in expanded
polynomial calculus. The quantitative rate comes from the rank
estimate. We make no claim for arithmetic circuits representing
proof lines.

Alekseev et al.~\cite{AGIPRT} prove lower bounds for semantic
depth-three and depth-four polynomial calculus over $\F_2$.
There is genuine overlap in the representation of lines.
Over $\F_2$, after substitution a line here is a sum of products
of polynomials of degree at most $a$. On the cube each product
depends only on its formal support. Thus the number of distinct
nonzero product functions in this representation is at most $J$,
and it can be smaller. The inference rules differ. Their system
allows arbitrary sound binary inferences, and their lower bounds
use additional information about the input. Theorem~\ref{thm:main}
uses the two syntactic rules of $\PC$ to obtain a bound from
ordinary degree hardness under the stated premise conditions.
Example~\ref{ex:long} illustrates the role of those conditions.

The flow argument uses the characteristic obstruction
of~\cite{BGIP}, the clause exchange model of~\cite{LiD} and the
character methods of~\cite{LiM,LiO}. The extra issue is that
each field may have arbitrarily many private variables, with
no restriction on the width of private clauses. The group
construction uses Barrington's commutator simulation~\cite{Bar}.
Nguyen~\cite{Nguyen} verified a related simulation by segment
induction in bounded arithmetic. Low-degree coordinates for
$p$-group products occur in Lee and Viola~\cite[Lemma~13]{LV}.
Section~\ref{sec:programs} uses the two ideas in a common proof
model. We charge for all prefix states and derive consistency
of repeated and inverted segments locally in $\PCR$.

\Needspace{12\baselineskip}
\section{The common multiplier}\label{sec:mult}

Write $V_j=\F_p[X]_{\le j}$ and $B_j=\sum_{i=0}^j\binom Ni$.
The space $\C_D\subseteq V_D$ is linear. Two facts will be used
throughout.
\begin{enumerate}
\item If $u\in\C_D$ and $\deg u+\deg v\le D$, then $uv\in\C_D$.
Multiply by the monomials of $v$ one symbol at a time and add.
\item Every polynomial of degree at most $D$ vanishing on the
Boolean cube belongs to $\C_D$. Reducing a power by $x_i^2-x_i$
costs no extra degree. The resulting multilinear polynomial is
zero by uniqueness of interpolation on the cube.
\end{enumerate}
Both assertions hold after any scalar extension $E/\F_p$,
including rational function fields. Indeed
\[
   (E\otimes\C_D)\cap E[X]_{\le j}
        =E\otimes(\C_D\cap V_j)\qquad (j\le D),
\]
by taking the kernel of the projection onto the higher
coefficients. This permits the first assertion to be applied
after cancellation. A polynomial over $\F_p$ lying in
$E\otimes\C_D$ already belongs to $\C_D$.

\begin{lemma}[Pang's common multiplier]\label{lem:pang}
Suppose $1\notin\C_D$, $1\le a\le k\le N$, $t\ge1$, and put
\[
 \Delta=(p-1)at,\qquad
 k+\Delta+a\le D,\qquad
 \eta=(1-1/p)B_{k-a}/B_k .
\]
Given $J$ finite lists $(g_{\nu,i})_i$ in $V_a$, suppose
$J(1-\eta)^t<1$. There exist $f\in V_k\setminus\C_D$ and products
\[
   P_\nu=\prod_{r=1}^t(1-L_{\nu,r}^{\,p-1}),\qquad
   L_{\nu,r}\in\spn_{\F_p}\{g_{\nu,i}:i\},
\]
such that
\begin{equation}\label{eq:pang}
 fP_\nu g_{\nu,i}\in\C_D,\qquad
 1-P_\nu=\sum_i U_{\nu,i}g_{\nu,i},\qquad
 \deg U_{\nu,i}\le\Delta-a .
\end{equation}
For the empty list use $P_\nu=1$.
\end{lemma}

This is the rank argument of~\cite[Sections~3--4]{Pang}.
We include the details to specify the truncated spaces used here
and to isolate the degree cost of every multiplication.

\begin{proof}
\hl{Specialization of a matrix}
For matrices $M_1,\ldots,M_r$ over $\F_p$, let the generic
combination $M(\lambda)=\sum_i\lambda_i M_i$ have rank $R$ over
$E=\F_p(\lambda_1,\ldots,\lambda_r)$. Some $c\in\F_p^r$ satisfies
\begin{equation}\label{eq:rank}
       \operatorname{rank}M(c)\ge(1-1/p)R .
\end{equation}
For $R>0$ choose a nonzero $R$-minor. Its determinant has degree
at most $R$. At $c$ its multiplicity is at least
$R-\operatorname{rank}M(c)$, since constant invertible row
operations make at least that many rows vanish there.

Here multiplicity means the least degree of a nonzero term after
translation to the point. A nonzero polynomial of total degree
at most $m$ in $r$ variables has sum of multiplicities on
$\F_p^r$ at most $mp^{r-1}$. For $r=1$ this is the root bound.
For $r>1$ let the highest power of the last variable be $h$,
with coefficient $A$. At a fixed point $u$ in the first $r-1$
variables choose a nonzero term of degree $\operatorname{mult}_u A$
in the expansion of $A$ about $u$. The corresponding coefficient
in the full expansion in those variables is a univariate
polynomial of degree $h$. Thus the sum above $u$ is at most
$p\,\operatorname{mult}_u A+h$. Sum over $u$ and use induction
with $\deg A\le m-h$. Applying this bound to the determinant
and averaging gives~\eqref{eq:rank}. For $R=0$ it is immediate.

\hl{When one generic map has the rank of the stack}
Fix a nonempty list $(g_i)_{i=1}^r$ and polynomials
$H_1,\ldots,H_s\in\F_p[X]$, all independent of $\lambda$.
Consider the maps
\[
 M_i: V_l\longrightarrow (V_D/\C_D)^s,\qquad
 u\longmapsto \bigl([u g_i H_j]\bigr)_{j=1}^s,
 \qquad \deg H_j\le h,\quad l+h+pa\le D .
\]
The stack is the map $u\mapsto(M_1u,\ldots,M_ru)$.
Write $L=\sum_i\lambda_i g_i$. If $M(\lambda)u=0$ over $E$,
then $uLH_j\in E\otimes\C_D$ for all $j$. Multiplying by
$L^{p-1}$ and using $g_i^p=g_i$ on the Boolean cube gives
\[
        u\Big(\sum_i\lambda_i^p g_i\Big)H_j\in E\otimes\C_D .
\]
All degrees fit the displayed budget. Hence
$\ker M(\lambda)\subseteq\ker M(\lambda^p)$. Corresponding
minors are $p$th powers, so the kernels have the same dimension
and are equal. Taking coordinatewise $p$th powers of a reduced
row-echelon basis of this kernel gives vectors in the same
kernel with the same pivots. They remain a basis. Uniqueness of
reduced row-echelon form forces every entry to be fixed under
Frobenius, and thus to belong to $\F_p$. This argument requires
no surjectivity of Frobenius on $E$.

For a vector over $\F_p$, membership in $\ker M(\lambda)$
is equivalent to membership in all the $\ker M_i$, by independence
of the indeterminates. Thus the generic rank equals the rank of
the stacked maps. This equality is specific to the maps above.

\hl{A filtration bound}
For a partial product $P$ of degree at most $b$ define
\[
 Z_P(j)=\{u\in V_j:uPg_i\in\C_D\ \text{for every }i\},
 \qquad c_P(j)=\dim V_j-\dim Z_P(j).
\]
When $k+b+a\le D$, the ratios $c_P(j)/B_j$ are nonincreasing
for $0\le j\le k$. To see this, choose a degree-compatible
monomial order. The monomials that do not lead a nonzero member
of $Z_P(k)$ give a basis modulo $Z_P(k)$ by elimination.
Those of degree at most $j$ give the corresponding basis modulo
$Z_P(j)$, since $Z_P(j)=Z_P(k)\cap V_j$.

These surviving monomials are squarefree by the Boolean equations,
and closed under divisors. Indeed, if $u\in Z_P(k)$ has degree
less than $k$, then $x_mu\in Z_P(k)$ for every variable $x_m$
by bounded multiplication. The leading monomials are therefore
closed under taking multiples up to degree $k$. If $A_j$ is
the number of surviving $j$-sets, counting incident pairs of
sizes $j,j+1$ gives $(j+1)A_{j+1}\le(N-j)A_j$. Thus the layer
fractions $A_j/\binom Nj$ decrease weakly, and so do their
cumulative weighted averages. In particular
\begin{equation}\label{eq:filtration}
     c_P(k-a)\ge c_P(k)B_{k-a}/B_k .
\end{equation}

\hl{One contraction}
Suppose $k+b+pa\le D$. Take $l=k-a$, $H_j=P g_j$ and $h=b+a$
in the stacked maps, so $l+h+pa=k+b+pa$. Their common kernel
is $Z_P(k-a)$. One inclusion follows by multiplying by $g_j$.
For the reverse, multiply $uPg_i^2\in\C_D$ by $g_i^{p-2}$
and use $g_i^p=g_i$ on the cube. The map
$V_k\to(V_D/\C_D)^r$ given by $v\mapsto([vPg_j])_j$ has
kernel $Z_P(k)$. Consequently~\eqref{eq:rank} gives a linear
combination $L$ of the $g_i$ such that the image of $L V_{k-a}$
modulo $Z_P(k)$ has dimension at least $(1-1/p)c_P(k-a)$.

For $P'=P(1-L^{p-1})$ we have
\[
 Z_{P'}(k)\supseteq Z_P(k)+L V_{k-a}.
\]
For the first summand use bounded multiplication. For the second
use $L-L^p=0$ on the cube. Both calculations use degree at most
$k+b+pa$. By~\eqref{eq:filtration},
$c_{P'}(k)\le(1-\eta)c_P(k)$.

\hl{One multiplier for all lists}
Start each list with $P=1$. At the last contraction we may take
$b=(t-1)(p-1)a$, so $k+b+pa=k+\Delta+a\le D$.
All $Z_P(k)$ contain $\C_D\cap V_k$. In the common quotient
$V_k/(\C_D\cap V_k)$ of positive dimension $m_0$, the final
subspace for each list has codimension at most $m_0(1-\eta)^t$.
The sum of these codimensions is smaller than $m_0$. Any nonzero
class in their intersection supplies $f$. The second identity
in~\eqref{eq:pang} follows by telescoping $1-P_\nu$, taking
one copy of $L_{\nu,r}$ out of each power $L_{\nu,r}^{p-1}$
and expressing it in the list. This saves $a$ in the degree
budget of its coefficient.
\end{proof}

\Needspace{16\baselineskip}
\section{A linear map on written monomials}\label{sec:transport}

We first give the inequality before choosing the parameters.
The degree of a derived line will never enter the calculation.

\begin{lemma}[Transfer to formal supports]\label{lem:transfer}
Suppose $1\notin\C_D$. Consider an expanded $\PC$ or $\PCR$
refutation over $K$ with a Boolean interpretation of maximum
weight $a$. Suppose that $\sigma(A)$
belongs to $\C_D^K$ for every premise $A$. Let $b$ bound $a$
and the weighted degrees of all premises. Take integers
$1\le a\le k\le N$ and $t\ge1$, and put
\[
 \Delta=(p-1)at,\qquad \eta=(1-1/p)B_{k-a}/B_k .
\]
If $k+2\Delta+b\le D$, the number $J$ of distinct supports satisfies
\begin{equation}\label{eq:obstruct}
                     J(1-\eta)^t\ge1.
\end{equation}
\end{lemma}
\begin{proof}
For each support $M$ occurring on a proof line, use the list
$(1-h_z)_{z\in M}$. Suppose~\eqref{eq:obstruct} fails.
Since $k+\Delta+a\le D$, Lemma~\ref{lem:pang} supplies a common
$f\in V_k\setminus\C_D$ and one $P_M$ per support, with
\[
 fP_M(1-h_z)\in\C_D\ (z\in M),\qquad
 1-P_M=\sum_{z\in M}U_{M,z}(1-h_z),\quad \deg U_{M,z}\le\Delta-a .
\]

Define a $K$-linear map $T$ on the span of the written formal
monomials by $T(m)=P_{\supp m}$. Powers remain distinct in the
domain. A monomial cancelled in a linear combination has the same
image in both summands. We will only use $T$ on this span.

\hl{Adjoining a short monomial}
Suppose $M$ and $B=M\cup\supp r$ are listed supports and $r$
is a monomial of weight $c\le b$. Put $H=\sigma(r)$, retaining
all multiplicities. The identity
\begin{equation}\label{eq:transport}
  P_B-HP_M=P_B(1-H)+HP_B(1-P_M)-HP_M(1-P_B)
\end{equation}
implies
\begin{equation}\label{eq:transport2}
                     f(P_B-HP_M)\in\C_D .
\end{equation}
Indeed, telescope $1-H$ over the factors of $r$, including
repetitions. Each term of the first summand after multiplication
by $f$ is a multiple of $fP_B(1-h_z)$ with $z\in B$. Expand
$1-P_M$ in the second summand and use $M\subseteq B$.
In the third summand expand $1-P_B$. Indices in $M$ are covered
by $fP_M(1-h_z)$. For every other index $z$, the product
$H(1-h_z)$ vanishes on the cube because $h_z$ is a Boolean
factor of $H$. The largest degree allowed by these expansions
is $k+2\Delta+c\le D$. In using the coefficient bound
$\Delta-a$ we charge at most $a$ for the corresponding $1-h_z$.
Thus each multiplication and each Boolean identity fits the budget.

\hl{Simulation}
We prove $fT(A)\in\C_D^K$ for every line $A$. For an initial line,
take $M=\varnothing$ and $r$ equal to each of its monomials in
turn. The empty support occurs in the final line and
$P_\varnothing=1$. Equation~\eqref{eq:transport2} gives
$fT(A)-f\sigma(A)\in\C_D^K$. The other term $f\sigma(A)$
belongs to this space since $\deg\sigma(A)\le b$ and
$\sigma(A)\in\C_D^K$.

Linear combinations follow by linearity. For a multiplication
$A\mapsto zA$, every monomial $m$ of $A$ contributes the distinct
monomial $zm$ to the next line. Both supports are therefore
listed. Since $\wt(z)\le a\le b$, apply~\eqref{eq:transport2}
with $r=z$ and $M=\supp m$
to obtain $fT(zA)-h_z fT(A)\in\C_D^K$. Multiplication of the
induction hypothesis by $h_z$ uses degree at most $k+\Delta+a$.
The last line gives $fT(1)=f\in\C_D^K$, a contradiction by
scalar descent. This proves~\eqref{eq:obstruct}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $b=D/4$ and
\[
 k=\lfloor D/4\rfloor,\qquad
 t=\left\lfloor\frac{D}{8(p-1)a}\right\rfloor,\qquad
 \Delta=(p-1)at\le D/8 .
\]
From $D\ge64pa$ we get $k\ge2a$, $b\ge a$ and
$t\ge D/(16(p-1)a)$. The budget in Lemma~\ref{lem:transfer}
holds since $k+2\Delta+b\le3D/4$.
Since $k\le N/4$, summing the decreasing binomial tail backwards
gives $B_k\le2\binom Nk$. Therefore
\[
 \frac{B_{k-a}}{B_k}
 \ge\frac12\frac{\binom N{k-a}}{\binom Nk}
 =\frac12\prod_{j=0}^{a-1}\frac{k-j}{N-k+1+j}
 \ge\frac12\left(\frac{D}{16N}\right)^a ,
\]
where $k-a+1\ge D/16$ and $N-k+1+j\le N$ for $0\le j<a$.
By~\eqref{eq:obstruct},
$\log s\ge\log J\ge-t\log(1-\eta)\ge t\eta$.
Substitution yields~\eqref{eq:main}.
\end{proof}

\Needspace{10\baselineskip}
\hl{Why the factor $f$ is retained}
Consider just the Boolean equations for two bits $x,y$ over $\F_2$.
Let symbols $u,v$ read $x,y$, respectively. Take $M=\{u\}$,
$B=\{u,v\}$ and use $P_M=P_B=x$, obtained by testing $1-x$
in both lists. The second test ignores $v$. With $f=y$ the
relations $fP_S(1-h_z)=0$ for $z\in S$ hold on the cube for
$S=M,B$. Yet $P_B-yP_M=x(1-y)$ is nonzero at $(1,0)$.
Multiplying by $f$ removes precisely this error. This illustrates
the local identity~\eqref{eq:transport2}.

The proof requires no algorithm for finding the interpretation or
$f$. Its use of supports also explains the expanded size convention.
A circuit might encode many different monomials in few gates.

\section{Private proofs and public clauses}\label{sec:exchange}

\subsection{A proof with several fields}

Fix a nonempty finite list of finite fields $K_i$ of
characteristics $p_i$. The input is a CNF on the original bits.
Represent a literal $l$ by its symbol $z(l)$, using the twin for
a negation. The polynomial of a clause $C$ is its falsity
indicator
\[
                 m_C=\prod_{l\in C} z(\neg l).
\]
Clauses are sets of literals. In particular $m_\varnothing=1$.
When ordinary $\PC$ is used on the base bits, replace $\bar x$
by $1-x$ in this polynomial.

\begin{definition}[Private and public certification]\label{def:dag}
Each field may use a finite set of private bits with a fixed
Boolean interpretation over its prime field, as in
Section~\ref{sec:intro}. Each additional private axiom must
become an identity on the entire original Boolean cube. The
symbol weights are at most $a$. The private axioms have weighted
degree at most $b_0$, including Boolean and twin axioms.
Both parameters are common upper bounds over the fields.

A certificate over $K_i$ exports a clause $C$ by giving a
$\PCR$ refutation from the input, the definitions and Boolean
axioms for that field, available earlier clauses, and temporary
units $z(l)=0$ for every $l\in C$. For example, exporting
$x\lor\neg y$ uses $x=0$ and $\bar y=0$, and makes
$\bar x y=0$ available. A private clause may mix original bits
and private bits of $K_i$ and is available only to that verifier.
A public clause uses original bits only and is available to all.
The proof is an acyclic list of such certificates ending in a
public empty clause. Earlier certificates may be used repeatedly.
\end{definition}

We count all expanded certificate sizes, written definitions,
messages and dependency references, charging at least one unit
per clause and per literal occurrence in it. All definitions for
a field must be consistent with one interpretation. Distinct
private bits may read identical functions. Fields can differ in
their private interpretations. Soundness follows by extending a
putative original solution by these functions and inducting along
the certificates. The bounds even allow interpretations to be
supplied as semantic witnesses, with no charge for proving their
validity. The lower bound therefore needs no assumption that
semantic validity can be checked in polynomial time. Derived lines may have arbitrarily high degree. Message widths
and the number of exchanges are unrestricted.

\begin{lemma}[Eliminating private messages]\label{lem:inline}
For any public target, there is a single $\PCR$ refutation over
its certifying field from the input, earlier public clauses,
the axioms of that field and the target's falsifying units.
Its size is polynomial in $2+s+N$, where $s$ is the whole proof
size and $N$ the original bit count. The maximum initial weighted
degree need not account for private message widths.
\end{lemma}
\begin{proof}
Process earlier private certificates of this field in their
given order. For a private conclusion $C$, derive the products
$m_C L$ for all lines $L$ of its certificate. If $L$ is a
premise already available, multiply it by the factors one at a
time. For each temporary unit $L$, its bit and twin occur as
a pair in $m_C L$. The equation $X\bar X=0$ follows by
subtracting $X^2-X$ from $X(X+\bar X-1)$. Multiply by the
remaining factors. Linear combinations and single-symbol
multiplications work with the common factor unchanged.
The last product is $m_C$, which is now available without the
temporary units. Finally replay the public target itself.

Each private certificate is processed once. A monomial factor
does not increase the number of terms of a line, and the
successive multiplications for any premise use at most the
written width of its target. This gives the polynomial bound
even for shared dependencies. Earlier public clauses remain
premises, so no calculation over another field is copied.
\end{proof}

\subsection{Doubled flow instances}

Let $H_1,\ldots,H_m$ be fixed nontrivial finite abelian groups,
written additively. For each $i$ take a connected bounded-degree
loopless graph $G_i$ of order $n_i=\Theta(n)$ with a common positive
edge expansion lower bound $h$. Thus a set of at most $n_i/2$
vertices has at least $h$ times its size in outgoing cut edges,
irrespective of orientation. Such bounded-degree families exist
\cite{HLW}. Orient the edges and replace each edge by two
parallel copies with the same orientation. For the resulting
graph take a variable $t_e\in H_i$ per edge and equations
\begin{equation}\label{eq:flow}
         \sum_e A_{ve} t_e=b_v,\qquad
         c_i=\sum_{v\in V(G_i)} b_v\ne0 ,
\end{equation}
where the integer incidence matrix $A$ has entries $+1,-1$
at opposite endpoints. Summing gives a contradiction.

Use a bit $X_{e,g}$ for each value $g$ of an edge, with an
at-least-one clause and pairwise exclusions. At a vertex forbid
every incident tuple failing its equation by one clause of
negative literals. Let $F_n$ be the conjunction on the $m$
disjoint sets of variables. The number of bits and the input
length are $\Theta(n)$. Width and occurrence are bounded by
constants. Charges may vary with $n$.

\begin{theorem}[Several fields with private definitions]\label{thm:flow}
Suppose every $p_j$ is coprime to every $|H_i|$.
For fixed $a,b_0$, every proof of $F_n$ in
Definition~\ref{def:dag} has size $\exp(\Omega(n))$.
More generally there are constants $c_0,c_1>0$ and $0<\lambda<1$
depending only on the fixed families, groups and fields, such that
if $1\le a\le c_0n$ and $b_0\le c_0n$, then for all sufficiently
large $n$,
\begin{equation}\label{eq:quant}
          \log(2+n+s)\ \ge\ c_1\,\frac{n}{a}\lambda^a .
\end{equation}
\end{theorem}

For instance, let $a\le\eps\log n$ with
$0<\eps<1/\log(1/\lambda)$. Under the premise condition, the
right side of~\eqref{eq:quant} is then at least a constant times
$n^{1-\eps\log(1/\lambda)}/\log n$. This gives a
stretched-exponential size lower bound. We prove the theorem in three
steps. First shorten public clauses by one restriction. Next
give a field-independent test of what these clauses may assert.
Finally apply Theorem~\ref{thm:main} to the first certificate
that would violate the test.

\subsection{One restriction of the public language}

\begin{lemma}[Restricting parallel pairs]\label{lem:pair}
There is a distribution of restrictions leaving one free edge
per parallel pair and preserving each total charge, for which the
probability that a nontautological clause of width $w$ on original
bits is not satisfied is at most $\exp(-\kappa w)$, for a fixed
$\kappa>0$.
\end{lemma}
\begin{proof}
Independently in each pair choose one copy uniformly and set its
block to a uniformly chosen group value. Subtract its two
contributions from the two charges. Their sum is zero. Forbidden
tuples either disappear or give exactly the forbidden tuples
of the residual equation. Exactly-one constraints on the fixed
blocks are satisfied.

Put $B=\max_i|H_i|$. At least $w/(2B)$ different pairs occur.
Choose one literal in each. Its probability of being made true
is at least $1/(2B)$, for either sign. The chosen events are
independent between pairs. Thus $\kappa=1/(4B^2)$ works.
\end{proof}

\subsection{Locally consistent flows over finite abelian groups}
\label{sec:test}

After such a restriction use $G_i$ for the remaining graph of
each component, and $b$ for the updated charges. Their totals
are still $c_i$. Write $E$ for the disjoint union of the edge
sets and $\Omega=\prod_i H_i^{E(G_i)}$. Choose $d=\lfloor\delta n\rfloor$
for a sufficiently small fixed $\delta>0$ such that
$3d<h n_i/4$ for every $i$. For $R\subseteq E$, $|R|\le3d$,
deleting the edges of $R$ leaves in each graph a unique
component $C_i(R)$ with more than $3n_i/4$ vertices. Otherwise
a union of components has size between $n_i/4$ and $3n_i/4$.
To find it take one component in that interval or accumulate
smaller ones until reaching the lower endpoint. Its cut is
too large. These large components are nested under further
deletion.

Choose $u_i\in C_i(R)$. In each graph subtract $c_i$ from the
charge at $u_i$ alone. Let $U_R$ be the projection onto $R$
of the flows with these corrected charges. They exist by solving
on a spanning tree from the leaves, since the new total is zero.
They form a coset of the kernel of the incidence homomorphism.
Thus $U_R$ is a nonempty coset. It is independent of the choices
of $u_i$. Moving the defect from $u_i$ to $v_i$ is accomplished
by adding a signed flow of value $c_i$ along a path between
them avoiding $R$, with incidence $+c_i$ at $u_i$ and $-c_i$
at $v_i$. For $R\subseteq R'$ of size at most $3d$, use defect
vertices in $C_i(R')$ for both choices. This gives
\begin{equation}\label{eq:project}
                         U_{R'}|_R=U_R .
\end{equation}
Every original residual row whose entire star lies in $R$
holds on $U_R$, since deleting that star isolates its vertex.

For a field $K$ of characteristic coprime to all $|H_i|$,
pass to a splitting field $L$ containing roots of unity of the
required orders. Write $R_j(K)$ for the $L$-span of characters
of $\Omega$ supported on at most $j$ edges. The support of a
character consists of the factors on which it is nontrivial.
The cyclic decomposition of each $H_i$ supplies a full character
basis. Indeed, on a cyclic group the characters are powers of a
primitive root, and orthogonality follows by summing a geometric
series. Group orders are invertible in $L$. Take products over
factors. In particular functions of at most $j$ edges lie in
$R_j(K)$, and $R_i(K)R_j(K)\subseteq R_{i+j}(K)$. A sum in
$R_j(K)$ may depend on many more than $j$ edges.

\begin{lemma}[Local zero test]\label{lem:zero}
There is an $L$-linear map $\Phi_K$ on $R_d(K)$, nonzero on $1$,
with the following properties.
\begin{enumerate}
\item For $f\in R_i(K)$ and $g\in R_j(K)$, if $i+j\le d$ and
$\Phi_K(f)=0$, then $\Phi_K(fg)=0$.
\item For $f$ depending only on $R$ with $|R|\le d$,
$\Phi_K(f)=0$ if and only if $f$ vanishes on $U_R$.
\end{enumerate}
\end{lemma}

This form of the character argument uses
\cite[Lemma~4.2]{LiM} and \cite[Lemma~6.2]{LiO}. We give the
details for arbitrary abelian alphabets and products of
components.

\begin{proof}
For characters $\chi,\psi$ of support size at most $d$, call
them equivalent when $\chi/\psi$ is constant on $U_R$ for the
union $R$ of their supports. Denote the constant by $r_{\chi\psi}$.
For a triple of characters take the union of all their supports,
of size at most $3d$. By~\eqref{eq:project} the ratios can be
tested there. This proves transitivity and
$r_{\chi\psi}r_{\psi\xi}=r_{\chi\xi}$ for equivalent characters.

In each class $B$ choose a representative $\psi_B$ and a distinct
basis vector $v_B$. Define
\[
                \Phi_K(\chi)=r_{\chi\psi_B}v_B\qquad(\chi\in B).
\]
In particular $\Phi_K(1)\ne0$. Multiplying the characters in
$f$ by a character $\tau$ supported on at most $j$ edges
preserves equivalence and each constant ratio. For a pair use
the union of its original supports and that of $\tau$, of size
at most $2i+j\le 3d$, and project to the supports after
multiplication. Thus every class cancellation persists. By
linearity in $g$ this proves (i).

For (ii) expand on characters supported in $R$. Restricted to
the coset $U_R$, they are nonzero scalars times characters of
its direction subgroup. Distinct such subgroup characters are
linearly independent by orthogonality. By~\eqref{eq:project},
proportionality and ratios on this table are exactly those used
in defining $\Phi_K$. Hence vanishing on it is precisely the
cancellation in each class.
\end{proof}

\subsection{The first public clause that fails the test}

For a residual public clause $C$ of width at most $w\le d$,
let $R$ be the edges it mentions. Call $C$ \emph{admissible}
if every tuple of $U_R$ satisfies it. This is a condition on
Boolean values common to all fields. Evaluate original bit
polynomials on $\Omega$ by their one-hot indicators. Each line
of ordinary degree $i$ evaluates into $R_i(K)$.

\begin{lemma}[Masking the target clause]\label{lem:mask}
Let the earlier residual public clauses be admissible, all of
width at most $w$. Let $D+w\le d$, with $D$ at least the
maximum input width and $w$. If $C$ of width at most $w$ is
not admissible, there is no degree-$D$ ordinary $\PC$
refutation over $\F_p$ from the residual input, the earlier
clauses and the units falsifying $C$, for any available
characteristic $p$.
\end{lemma}
\begin{proof}
Use $K=\F_p$ in Lemma~\ref{lem:zero}. Multiply the evaluated
image of every putative line by the falsity indicator $g$ of
$C$. The images of the input and earlier clauses already have
zero $\Phi_K$-image by (ii), including the vertex clauses by
the star observation. The Boolean axioms vanish pointwise.
Part (i) permits multiplication by $g$. A temporary unit
vanishes wherever $g=1$, so its product with $g$ is zero.

Linear combinations preserve the zero image. For multiplication
by a variable, the nonzero incoming polynomial has degree at
most $D-1$, since multiplication in the formal ring raises
degree by one. The masked product is therefore covered by
$(D-1)+w+1\le d$. A zero incoming polynomial is harmless.
The last line gives $\Phi_K(g)=0$, contrary to (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flow}]
Set $D=\lfloor d/2\rfloor$ and $w=\lfloor D/4\rfloor$.
Let $p_*=\max_j p_j$ and take $c_0=\delta/(192p_*)$.
For all sufficiently large $n$ we have $D\ge\delta n/3$ and
$w\ge\delta n/16$. Thus $D\ge64p_j a$ for every verifier
and $\max\{b_0,2a\}\le D/4$. Fixed input widths also fit $D/4$.

If $\log(2+n+s)\ge\kappa w/2$, the desired bound holds on
decreasing $c_1$. Otherwise apply Lemma~\ref{lem:pair} once to
all nontautological public clauses. The union bound
$s\exp(-\kappa w)<1$ gives a restriction making all those of
width greater than $w$ true. Specialize all interpretations by
the same bit assignments. They remain Boolean on the full
remaining cube, and neither semantic degrees nor premise weights
increase.

Ignore satisfied or tautological public clauses. Take the first
residual public clause $C$ that is not admissible. Such a clause
exists since the final empty clause fails on $U_\varnothing$.
Use Lemma~\ref{lem:inline} for its original certificate and then
specialize the resulting derivation. Set a fixed bit and its
twin to complementary constants. A satisfied premise becomes
zero. A tautology can be derived using $X\bar X=0$ and multiplication
by the remaining factors, so it need not be an initial line.
A target literal fixed false gives an already true falsifying
unit. Multiplication by a fixed symbol becomes scalar
multiplication. Zero lines can be omitted or obtained by
subtraction. Consequently the resulting single-field refutation
has size $s'\le(2+n+s)^A$ for a fixed $A$.

Take as $\mathcal Q$ the base-bit system of Lemma~\ref{lem:mask}
for this target, including the Boolean axioms. It has
$N=\Theta(n)$ bits and $1\notin\C_D$. We chose $\delta$ small
enough that $D\le N$.
Interpreting twins by complements sends the input, earlier public
clauses and target units to premises of $\mathcal Q$. All private
axioms and Boolean identities vanish on the cube, hence belong
after substitution to $\C_D^K$. Their weights are within the
budget. Theorem~\ref{thm:main} implies
\[
 A\log(2+n+s)\ge\log s'\ge
 \frac{D}{32p_j a}\left(\frac{D}{16N}\right)^a
 \ge c_*\frac{n}{a}\lambda^a
\]
where we may take $c_*=\delta/(96p_*)$ and
$\lambda=\delta/(48C_0)$ for any fixed $C_0>\delta$ with $N\le C_0n$.
In the first case above, $\log(2+n+s)\ge\kappa\delta n/32$.
Consequently $c_1=\min\{\kappa\delta/32,c_*/A\}$ works in
both cases, proving~\eqref{eq:quant}. For fixed $a$ the right
side grows linearly, so $s$ is exponential in $n$.
\end{proof}

\section{Which characteristics suffice for abelian flows?}\label{sec:primary}

For a prime $p$ write $H_{(p)}$ for the $p$-primary part of a
finite abelian group $H$ and $b_{(p)}$ for the projection of
$b$ onto that direct summand. The order of the group by itself
does not determine the answer. In $\mathbb Z/6\mathbb Z$, for
example, the element $2$ has order three and has zero
$2$-primary component.

\begin{theorem}[Primary charge criterion]\label{thm:primary}
In the setting of~\eqref{eq:flow}, let $S$ be the set of
available characteristics. If $(c_i)_{(p)}\ne0$ for some $i$
and $p\in S$, there is an ordinary polynomial-size,
constant-degree refutation over that field on the input bits
alone. If every such component vanishes, the lower bound
\eqref{eq:quant} holds for Definition~\ref{def:dag} in the
parameter range of Theorem~\ref{thm:flow}, with constants adapted
to the groups and fields. In particular, for fixed total charges
$c_i$ and fixed bounds $a\ge1$, $b_0\ge2$, a polynomial-size
proof exists if and only if $(c_i)_{(p)}\ne0$ for some $i$ and
some $p\in S$.
\end{theorem}

For the single component modulo six with total charge two,
characteristic three therefore suffices. Characteristic two
alone gives exponential cost for fixed bounds. We give two
facts used both here and in the program construction.

\begin{lemma}[Identities on a product]\label{lem:product}
On a product of bounded-size one-hot blocks, any polynomial of
fixed degree in the positive indicators that vanishes on the
product has a bounded-degree polynomial-size derivation from
the domain clauses and Boolean axioms. On a bounded number of
bits, any fixed-degree polynomial vanishing on the satisfying
assignments of a system of bounded-degree equations has a
bounded-size, bounded-degree derivation from the system and the
Boolean and twin axioms, as applicable.
\end{lemma}
\begin{proof}
For the local assertion first replace twins by complements and
reduce powers with Boolean axioms. By expanding $1=x+(1-x)$,
the multilinear function is the sum of Boolean point indicators
weighted by its values. At a point where the value is nonzero,
some premise is nonzero. Multiply it by the point indicator,
reduce, and divide by its value there. This derives the point
indicator. The argument uses only constantly many bits. All
reductions follow by monomial multiples of axioms.

In particular the sum of the indicators in a block is one and
products of distinct indicators in it vanish. Reduce each
monomial to at most one indicator per block and eliminate one
distinguished value in each block using its sum equation.
Each monomial produces boundedly many terms at fixed degree.
The constant and remaining point indicators on one block form
a basis of its functions. Their tensor products are independent,
so a vanishing polynomial reduces to zero. Adding the successive
differences gives the requested derivation.
\end{proof}

\begin{lemma}[Ordered products in a $p$-group]\label{lem:nil}
For a finite $p$-group $P$ and a field $K$ of characteristic $p$,
let $I$ be the augmentation ideal of $K[P]$, the kernel of
summing the coefficients of the group basis $[g]$. Then $I^{|P|}=0$.
In a product of factors of the form $1+u_j$, where the $u_j$
are polynomials with coefficients in $I$ and degree at most one,
all group basis coefficients have degree at most $|P|-1$.
\end{lemma}
\begin{proof}
For $P=1$ this is immediate. Otherwise the class equation gives
a central element $z$ of order $p$. The map onto the algebra
of $P/\langle z\rangle$ has kernel $([z]-1)K[P]$, spanned by
differences of basis elements in the same coset. By induction
$I^{|P|/p}$ lies in this kernel. Its $p$th power vanishes since
$[z]-1$ is central and $([z]-1)^p=0$. In the ordered expansion
every choice of at least $|P|$ of the $u_j$ thus vanishes.
For fixed $P$ the remaining choices are polynomially many in
the number of factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:primary}]
\hl{A nonzero visible charge}
Fix a component with group $H$ and $P=H_{(p)}$ where the
projected charge is nonzero. Use additive notation for $P$,
with algebra unit $[0]=1$. For an integer vector $r$ on its
edges put
\[
 W(r)=\prod_e\left(1+\sum_{g\in H}X_{e,g}
                         \big([r_e g_{(p)}]-1\big)\right).
\]
On legal edge values this is $[\sum_e r_e(t_e)_{(p)}]$.
By Lemma~\ref{lem:nil} its coefficients as a formal polynomial
have degree at most $|P|-1$. We use each group-algebra equation
as a list of scalar equations over $K$.

For a vertex row $r_v$ of the incidence matrix, the equation
$W(r_v)=[(b_v)_{(p)}]$ follows locally from the vertex clauses
and the domain clauses of the incident edges.
For any $r,r'$ the identity $W(r+r')=W(r)W(r')$ holds on the
legal product and hence has a bounded-degree polynomial-size
coefficientwise derivation by Lemma~\ref{lem:product}. Accumulate
the rows one at a time. At each step multiply the previous
coefficient equations by the expanded coefficients of the next
factor and use its value. This costs at most twice the fixed
degree bound for the products, in addition to the local domain
derivations. At the end $W(0)=1$ equals $[(c_i)_{(p)}]$,
a different basis vector. One scalar equation gives a refutation.
To use this ordinary $\PC$ proof as a single empty-clause
certificate, first replace the twins in each required input
clause polynomial by complements. Each replacement uses a
multiple of a twin axiom at bounded cost since input widths are
bounded. Then replay the ordinary proof in $\PCR$.

\hl{All visible charges vanish}
In each group decompose $H=H_S\oplus H_*$ into the sum of the
primary parts in $S$ and the remaining parts. On the $H_S$
component the charges sum to zero. Fix a flow $r_e$ realizing
them along a spanning tree. Set each bit for $(u,g)$ with
$u\ne r_e$ to zero and retain the bits for $(r_e,g)$ as the
one-hot block for $H_*$. Each original vertex clause is either
satisfied or becomes the corresponding forbidden tuple clause
for the residual flow. In every component the residual total
charge is nonzero by~\eqref{eq:flow}, so $H_*$ is nontrivial. Every verifying characteristic is now
coprime to every residual group order.

This substitution is a restriction of the original cube.
Fix the twins of the deleted bits to one. Specialize every certificate
and keep its private bits with their restricted interpretations.
A satisfied conclusion can be skipped, a false literal deleted,
and any tautological premise derived from the Boolean and twin
axioms as in Lemma~\ref{lem:inline}.
The definitions remain identities and all weight bounds persist.
The cost increases at most polynomially, as in the proof of
Theorem~\ref{thm:flow}. Applying that theorem to the residual
product gives the bound with adjusted constants.
\end{proof}

\begin{example}[Why Boolean values matter]\label{ex:sign}
Consider one doubled flow modulo two of total charge one and a
field of odd characteristic. Theorem~\ref{thm:primary} gives an
exponential bound for the Boolean model with fixed parameters.
If one allows field-valued variables $Y_e=X_{e,0}-X_{e,1}$,
with no Boolean axiom on $Y_e$, the familiar sign representation
of Tseitin equations~\cite{DMM,Mouli} gives a short proof.
The local equations are
\[
              Y_e^2=1,\qquad
              \prod_{e\ni v}Y_e=(-1)^{b_v}.
\]
They follow at constant cost by substituting the linear definitions
and using the local clauses. For a set of vertices $U$ keep the
equation $\prod_{e\in\partial U}Y_e=(-1)^{\sum_{v\in U}b_v}$.
To add a vertex, multiply this equation by its star monomial,
use the vertex equation and remove repeated factors with $Y_e^2=1$.
Each step uses only polynomially many sparse lines. The last
equation gives $1=-1$. The definitions are linear and use
disjoint blocks. Their values on legal blocks can be $-1$,
so Theorem~\ref{thm:main} does not apply.
\end{example}

\begin{example}[Why private premise weights matter]\label{ex:long}
Drop the bound on $b_0$ in Definition~\ref{def:dag} but keep
the Boolean interpretation and require every private axiom to
hold on the full cube. Consider any unsatisfiable CNF with
clauses $C_1,\ldots,C_m$ of bounded width. Introduce a bit $z_i$
for satisfaction of $C_i$, with interpretation the multilinear
form of $1-m_{C_i}$ after replacing twins by complements.
Write $Z_j=\prod_{i=1}^j z_i$ for a monomial, with $Z_0=1$.
Use the private axioms
\[
       z_i-1+m_{C_i}=0\quad(1\le i\le m),\qquad Z_m=0 .
\]
The last axiom holds on the entire cube since every assignment
falsifies some clause. All individual interpretations have
bounded degree. Subtract the input equations to obtain $z_i-1=0$.
Starting with $z_1-1$, derive each successive equation using
\[
              Z_j-1=z_j(Z_{j-1}-1)+(z_j-1).
\]
Subtracting $Z_m$ gives a contradiction. This uses only linearly
many monomial occurrences and at most quadratic length even if
all factors are written out.

This is the conjunction argument for semantic depth-four proofs
in~\cite{AGIPRT}, expressed as a single high-weight private
identity. It shows that bounded symbol weights alone do not
suffice for Theorem~\ref{thm:flow}. The last axiom has weight
at least $m$, and its substituted polynomial need not lie in
$\C_D^K$. The example does not separate the two premise tests
in Theorem~\ref{thm:main}.
\end{example}

\section{A separation between group programs}\label{sec:programs}

A program over a fixed finite group $G$ is a word of instructions
$(i,g_0,g_1)$. Each appends $g_{x_i}$ on the right of the
current product, starting at $1_G$. Constants are allowed.
Every input bit is an original bit. Programs can repeat queries
in any order, but cannot query the output of another program.
We include a one-hot block for the product after every prefix,
the initial state, and the bounded-arity Boolean tables for the
transitions. The clauses of a table forbid its excluded tuples.
All instructions, states and definitions are charged. Prefix
states are private and all of them may occur in proof lines.
We count one unit per index in the size estimates below. In this
section the only private axioms are those for the specified
programs, together with Boolean and twin axioms.

\Needspace{15\baselineskip}
\begin{theorem}[Same input, different program groups]\label{thm:program}
Fix a prime $p$ and a finite field of characteristic $p$. On a
doubled expander flow contradiction over $\mathbb Z/\ell\mathbb Z$
for a prime $\ell\ne p$, the following hold.
\begin{enumerate}
\item With any fixed finite list of finite $p$-groups, the above
programs require exponential proof size, even with arbitrary
private clause reuse. This remains true for several verifying
fields $K_j$ with $p_j=\operatorname{char}K_j\ne\ell$, when each
uses a fixed finite list of finite $p_j$-groups. Public clause
exchange is unrestricted.
\item For every fixed finite nonsolvable group $G$, there are
polynomial-size constant-degree $\PCR$ refutations with the
program definitions. Degree here is formal degree in the enlarged
variable set. We impose no bound on the degrees of the state
functions in the original bits. The construction works over
any field.
\end{enumerate}
In particular one can take $p=2$, $\ell=7$ and $G=A_5$ in
the second assertion, on the same formulas as in the first.
The separation persists under a common polynomial bound on the
number of state bits, provided the bound is large enough for the
construction in \textup{(ii)}.
\end{theorem}

\begin{proof}[Proof of (i)]
Lee and Viola~\cite[Lemma~13]{LV} give a bounded-degree
coordinate description of controlled $p$-group products. We
need a uniform bound for every one-hot prefix bit, including
when queries recur. For one instruction consider in $K[G]$
the factor
\[
            [g_0]+x_i([g_1]-[g_0]).
\]
Its difference from the algebra unit has coefficients in the
augmentation ideal. On the original Boolean cube the group
basis coefficients of a prefix product are exactly its state
indicators. Lemma~\ref{lem:nil} bounds their degrees by
$|G|-1$ before multilinearization, even for repeated queries.
The initial state, exactly-one and transition axioms are identities
after interpretation on the full cube. They use a bounded number
of bits and have bounded weighted degree. A fixed Boolean circuit
for an individual transition can also be used, since each of its
internal bits is a function of a bounded number of such bits.
Theorem~\ref{thm:flow} applies with fixed parameters independent
of the number and lengths of the programs.
\end{proof}

\subsection{Certifying a Boolean computation}

The distinction between computing a bit and deriving its
relations with other bits matters here. We need the latter
inside $\PCR$. A Boolean circuit in this subsection has binary
AND gates, unary NOT gates, constants and original inputs.
Gate definitions are given by their truth tables.

\begin{lemma}[Local certification of program copies]\label{lem:compile}
Fix a finite nonsolvable group $G$. Suppose a Boolean circuit
has $t$ nodes and depth $d$. There are nonnested programs of
total size at most $(t+1)C_G^{d+1}$ with the following property.
For each internal gate one can designate a state bit so that all
the gate definitions on the designated bits and original inputs
are derivable from the program definitions by $\PCR$ in degree
$O_G(1)$ and size at most $(t+1)C_G^{d+1}$, increasing $C_G$
if necessary.
\end{lemma}

\begin{proof}
Let $P$ be the stable term of the derived series of $G$.
It is nontrivial and $P=[P,P]$. For each $a\in P\setminus\{1\}$
fix one expression
\[
              a=\prod_j[b_j,c_j],\qquad [b,c]=bcb^{-1}c^{-1}
              \quad(b_j,c_j\in P\setminus\{1\}).
\]
This is possible since inverses of commutators are commutators
and trivial factors may be dropped.

Following Barrington~\cite{Bar}, for every node $v$ and target
$a$ build a word $W(v,a)$ to return $a$ on truth and $1$ on
falsity. For an input or a constant one instruction suffices.
For a NOT gate on $u$ use $a W(u,a)^{-1}$. For an AND gate
on $u,w$ use
\[
              \prod_j [W(u,b_j),W(w,c_j)] .
\]
Inverses reverse the order and invert both choices at each
instruction. Expand these as literal words on original bits.
Let $m$ be the largest number of commutators in a chosen
expression. The maximum word length through depth $j$ satisfies
$L_0\le1$ and $L_j\le\max\{1+L_{j-1},4mL_{j-1}\}$. Each node
has at most $|G|$ targets. Include separate runs with prefix
states for all these words, of total length at most
$t|G|(4m)^d$.

\hl{Comparing a segment with a separate run}
A related use of induction on program segments appears in
Nguyen's bounded-arithmetic verification~\cite{Nguyen}. Here the
prefix variables let us express each step by a constant-size table.
If a child word has states $u_0=1,u_1,\ldots,u_L$ and a copy starts
at parent state $s$, write $z_j$ for the state after $j$ instructions
of the segment. Derive the corresponding table
\[
        z_j=s u_j\quad\text{or}\quad
        z_j=s u_L^{-1}u_{L-j}
\]
for a forward or reversed inverse copy, respectively.
At zero both equal $s$. For a forward step use the same input bit
in the two transition tables. For a reversed step, if
$u_{L-j+1}=u_{L-j}g$, the parent appends $g^{-1}$. Hence
\[
 z_j=z_{j-1}g^{-1}
    =s u_L^{-1}u_{L-j+1}g^{-1}=s u_L^{-1}u_{L-j}.
\]
Only the six state blocks for $s,u_L,z_{j-1},z_j,u_{L-j+1}$
and $u_{L-j}$ and the common input bit are needed for this
step. Lemma~\ref{lem:product} derives the forbidden tuples of
the new relation at constant cost per instruction.

\hl{Deriving the gate relations}
Fix one target $a_*\ne1$ and use the bit testing final state $a_*$
of $W(v,a_*)$ as the bit of gate $v$. Inductively derive, for
every $a$, that the separate run for $v,a$ ends at $a$ or $1$
according to that same bit. At leaves use the actual input or
constant. At a gate, the segment comparisons relate all boundary
states to its child endpoints. Under the child relations, the
NOT word implements negation. Every commutator in the AND
word is trivial if either child is false, and their product is
$a$ otherwise. There are only constantly many targets and
boundary states per gate. Local inference therefore gives both
the simultaneous endpoint relations and the gate table for the
designated bit. The resulting degrees are bounded independently
of the depth. All comparisons and local derivations together
have the asserted size.
\end{proof}

For $A_5$ there is also an explicit choice using only the
$24$ five-cycles as targets. With permutations composed from
right to left,
\[
       [(1\,3\,5\,4\,2),(1\,3\,4\,2\,5)]=(1\,2\,3\,4\,5).
\]
Conjugate this identity by permutations in $S_5$ to reach each
target. All resulting instructions stay in $A_5$. The prefix
blocks here encode group products and have $60$ indicator bits.

\subsection{A common addition tree}

\begin{proof}[Proof of Theorem~\ref{thm:program}\textup{(ii)}]
We first describe a bounded-degree proof with auxiliary gate
definitions. Fix an order $v_1,\ldots,v_n$ of the vertices of
one graph, and let $r_j$ be its $j$th signed incidence row.
Write $q_j=r_1+\cdots+r_j$ and $q_0=0$, using coefficients
modulo $\ell$. Choose one balanced binary tree with the actual
edge positions as its leaves. For each $r_j$ and each $q_j$
build an independent copy of this tree. Its leaf for edge $e$
reports the coefficient times $t_e$, and each internal node
adds its two values modulo $\ell$. Values have a fixed Boolean
encoding. Assign fixed outputs to every invalid edge block and
every invalid internal code, so the circuits are total on the cube. Use constant leaves for zero coefficients. These
computations require $O(n^2)$ Boolean gates and depth $O(\log n)$.
In particular a prefix tree does not read the previous prefix tree.

We verify the needed statements by local inference. In each tree
derive validity of the codes from the leaves up. For a row $r_j$,
only the bounded star of $v_j$ has nonzero coefficients.
Keeping the star assignment as a condition, propagate the values
of the nodes by deriving their truth tables together with these
star bits. Each step is local. Bad assignments are excluded by
the input. The root therefore reports $b_{v_j}$.
At corresponding nodes of the three trees for $q_j,q_{j-1},r_j$
derive the relation
\[
       \text{value for }q_j
          =\text{value for }q_{j-1}+\text{value for }r_j .
\]
At a leaf this uses one edge block. At a parent it follows from
the two child relations and commutativity of addition. Induction
at the roots now forces the last prefix to report the nonzero
total charge. But $q_n=0$ and every leaf of that tree is zero.
This is a local contradiction at the root.

Every inference here uses a bounded number of bits, with constant
degree and polynomial total cost. Convert the fixed addition and
leaf tables to AND and NOT circuits. Lemma~\ref{lem:compile}
supplies the gate relations on program bits. Use the same local
inferences on those bits. Since the depth is logarithmic, the
expanded words, all their definitions and the algebraic proof
have polynomial total size.
\end{proof}

\Needspace{14\baselineskip}
\hl{When the group already contains the flow alphabet}
If $\ell$ divides $|G|$, choose an element $g\in G$ of order
$\ell$ by Cauchy's theorem. A simpler construction works even
for a cyclic group of order $\ell$. For each vector $r_j,q_j$
and $q_0$, read every bit $X_{e,h}$ once in a common order.
For vector $r$ append $g^{r_e h}$ on a one and the identity
on a zero. For each prefix length $k$, derive the table
\[
             S_k(q_j)=S_k(q_{j-1})S_k(r_j)
\]
for the three prefix states. Start from the identity and use
the three transitions on the same bit, keeping the states in
$\langle g\rangle$. All these are local inferences. For a row,
condition on its star as above to derive the endpoint
$g^{b_{v_j}}$. The last prefix sum then forces the identity to
equal a nonidentity element. The $O(n)$ words each have length
$O(n)$, with constant work per comparison. This gives $O(n^2)$
size at constant degree, or $O(n^2\log n)$ bits if indices
are encoded in binary. The choice $\ell=7$, $G=A_5$ in
Theorem~\ref{thm:program} rules out this shortcut since $7\nmid60$.

\Needspace{13\baselineskip}
\hl{Reading the separation}
The following three choices use the same doubled flow modulo
seven and the same verifying field $\F_2$. The program group
is the only change.
\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}lll@{}}
\toprule
Program group & Proof size & Reason\\
\midrule
Any fixed $2$-group & Exponential lower bound & Bounded degrees of state functions\\
Cyclic group of order $7$ & $O(n^2)$ upper bound & Direct accumulation of residues\\
$A_5$ & Polynomial upper bound & Locally certified Boolean gates\\
\bottomrule
\end{tabular}
\end{center}
All three models charge for every prefix. The two upper bounds
have constant formal degree. The lower bound allows unbounded
formal degree but uses the bounded degree of the individual
state functions on the original cube.

\hl{Scope}
The proof of Theorem~\ref{thm:flow} uses restrictions on both
the private deductions and the public messages. Privately, the
symbols must be Boolean on the full cube and have controlled
interpretation degrees. Their initial equations must also have
controlled weight. These hypotheses allow the same multiplier
to handle every written support. Examples~\ref{ex:sign}
and~\ref{ex:long} show what can fail when either condition
is removed.

Publicly, fields exchange only clauses on the original bits.
This lets one restriction shorten all surviving public clauses
and one family of local flow tables test them in all the fields.
The argument supplies no corresponding test for messages
containing private state bits.
 
\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\begin{thebibliography}{99}

\bibitem{AGIPRT}
Y. Alekseev, S. Gryaznov, D. Itsykson, T. Pitassi,
R. Robere and I. Tzameret.
Hard instances for strong semantic proof systems:
CNFs for depth-four PC and deep instances for $\mathrm{AC}^0[2]$-Frege.
\href{https://eccc.weizmann.ac.il/report/2026/316/}{ECCC TR26-316}, 2026.

\bibitem{ABRW}
M. Alekhnovich, E. Ben-Sasson, A. A. Razborov and A. Wigderson.
Space complexity in propositional calculus.
\emph{SIAM J. Comput.} \textbf{31} (2002), 1184--1211.
\doi{10.1137/S0097539700366735}.

\bibitem{Bar}
D. A. Barrington.
Bounded-width polynomial-size branching programs recognize
exactly those languages in $\mathrm{NC}^1$.
\emph{J. Comput. System Sci.} \textbf{38} (1989), 150--164.
\doi{10.1016/0022-0000(89)90037-8}.

\bibitem{Braun}
K. Braun. An exponential lower bound for the bit pigeonhole
principle in resolution over parities. Preprint, 2026.
\href{https://arxiv.org/abs/2609.23015}{arXiv:2609.23015}.

\bibitem{BGIP}
S. R. Buss, D. Grigoriev, R. Impagliazzo and T. Pitassi.
Linear gaps between degrees for the polynomial calculus modulo distinct primes.
\emph{J. Comput. System Sci.} \textbf{62} (2001), 267--289.
\doi{10.1006/jcss.2000.1726}.

\bibitem{DMM}
Y. Dahiya, M. Mahajan and S. Mouli.
New lower bounds for polynomial calculus over non-Boolean bases.
In \emph{SAT 2024}, LIPIcs \textbf{305}, article 10.
\doi{10.4230/LIPIcs.SAT.2024.10}.
See also S. Mouli's comment of 22 February 2026 on
\href{https://eccc.weizmann.ac.il/report/2023/132/}{ECCC TR23-132}.

\bibitem{GL}
N. Galesi and M. Lauria.
Optimality of size-degree tradeoffs for polynomial calculus.
\emph{ACM Trans. Comput. Logic} \textbf{12} (2010), article 4.
\doi{10.1145/1838552.1838556}.

\bibitem{HLW}
S. Hoory, N. Linial and A. Wigderson.
Expander graphs and their applications.
\emph{Bull. Amer. Math. Soc.} \textbf{43} (2006), 439--561.
\doi{10.1090/S0273-0979-06-01126-8}.

\bibitem{IMP}
R. Impagliazzo, S. Mouli and T. Pitassi.
Lower bounds for polynomial calculus with extension variables over finite fields.
In \emph{CCC 2023}, LIPIcs \textbf{264}, article 7.
\doi{10.4230/LIPIcs.CCC.2023.7}.
See also the authors' comment on
\href{https://eccc.weizmann.ac.il/report/2022/038/}{ECCC TR22-038}.

\bibitem{IPS}
R. Impagliazzo, P. Pudl\'ak and J. Sgall.
Lower bounds for the polynomial calculus and the Gr\"obner basis algorithm.
\emph{Comput. Complexity} \textbf{8} (1999), 127--144.
\doi{10.1007/s000370050024}.

\bibitem{LV}
C. H. Lee and E. Viola.
Pseudorandom bits for non-commutative programs.
In \emph{CCC 2025}, LIPIcs \textbf{339}, article 9.
\doi{10.4230/LIPIcs.CCC.2025.9}.

\bibitem{LiM}
Y. Li. Method bases and genuine cooperation in polynomial calculus.
Preprint, 2026. \doi{10.5281/zenodo.25683779}.

\bibitem{LiD}
Y. Li. Structural complexity of mathematical methods:
method bases, certified interaction, and sparse criteria for short proofs.
Preprint, 2026. \doi{10.5281/zenodo.25683189}.

\bibitem{LiO}
Y. Li. The order of clause exchange in polynomial calculus.
Preprint, 2026.
\href{https://hexagonmath.org/2612.09261v1}{Hexagon 2612.09261v1}.

\bibitem{Mouli}
S. Mouli.
Polynomial calculus sizes over the Boolean and Fourier bases are incomparable.
Preprint, 2024. \href{https://arxiv.org/abs/2403.03933}{arXiv:2403.03933}.

\bibitem{Nguyen}
P. Nguyen. The equivalence of theories that characterize ALogTime.
\emph{Arch. Math. Logic} \textbf{48} (2009), 523--549.
\doi{10.1007/s00153-009-0136-4}.
See Lemma~4.7 of the
\href{https://www.cs.toronto.edu/~pnguyen/studies/VNC1.pdf}{author's manuscript}.

\bibitem{Pang}
S. Pang. A degree--size relation for resolution over polynomials.
Preprint, 2026.
\href{https://arxiv.org/abs/2610.00837v2}{arXiv:2610.00837v2}.

\end{thebibliography}
\endgroup
\end{document}